\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Adam Guetz},pdftitle={The critical variety of a positroid cell: irreducibility, equations, and an effective positive description}}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Meas}{Meas}
\DeclareMathOperator{\Crit}{Crit}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Frac}{Frac}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Critf}{\Crit_f}
\newcommand{\Crito}{\Crit_f^{\circ}}

\title{The critical variety of a positroid cell:\\
irreducibility, equations, and an effective positive description}
\author{Adam Guetz\thanks{Learned Response Labs. ORCID
\href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}.
\texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}.
See “A note on process” for authorship and review status.}}
\date{December 23, 2026}

\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{slashbig}{002F}
\pdfglyphtounicode{slashBig}{002F}
\pdfglyphtounicode{slashbigg}{002F}
\pdfglyphtounicode{slashBigg}{002F}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{uniondisplay}{22C3}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{tildewide}{0303}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{intersectiondisplay}{22C2}

\begin{document}
\maketitle

\begin{abstract}
Galashin's Problem~5.2 asks, for the critical variety $\Critf$ of a loopless bounded affine permutation
$f$: (1) to show $\Critf$ is irreducible of dimension $d_f=n-c_f$ and to describe it by polynomial
equations; (2) to show the open critical image
$\Crito=\{\Meas_f(t): t\in(\C^*)^n\ f\text{-admissible}\}$ is open in $\Critf$; and (3) to describe
$\Crit_f^{>0}$ inside $\Pi_f^{>0}$ by polynomial equations and inequalities. We present proof
candidates for an affirmative answer to (1) and an answer to (3) in an effective lifted sense, and cite
a companion paper for a negative answer to (2) as written. For (1): $\Critf$ is the closure of the
image of the admissible open subset of a gauge
torus, so irreducible; the holomorphic logarithmic Jacobian of the twisted-necklace ratio map at a
unitary positive point equals $-i H_f$, whose rank $d_f$ (via the winding-one partition and the
cotangent cycle inequality) gives the dimension; and the homogeneous prime ideal $I(\Critf)$ is the
kernel of an explicit Fourier-minor implicitization from the full ungauged parameter torus. On every
reduced-plabic-graph chart, $I(\Critf)$ is moreover the elimination image, under the monomial exponent
map of Galashin's Proposition~5.12, of a \emph{universal centered-conic ideal} in $\Gr(2,n)$, cut out by
the Pl\"ucker quadrics and one explicit quartic-index cubic, whose projective saturation is prime for
every $n\ge2$. For (2): already for the top cell of $\Gr(2,4)$ the image $\Crit_{2,4}^{\circ}$ is \emph{not} Zariski
open in $\Crit_{2,4}$. It meets an explicit two-torus of critical limits in exactly four points.
For (3): an all-cell \emph{lifted} description, $X\in\Crit_f^{>0}$ iff an
explicit finite disjunction of basic semialgebraic systems in the Pl\"ucker coordinates and lifted
angle variables is satisfiable --- built on Galashin's confluent basis theorem (Thm.~6.9), valid on
every collision stratum --- so real quantifier elimination yields, for each fixed $f$, a terminating
algorithm for a quantifier-free Pl\"ucker-only description. The same framework gives proof candidates
that increasing cycles generate the integral cycle lattice of every strand crossing graph and, on the
narrower but uniform class of connected minimal cells, for a geometric cyclic-chord system. For
minimal cactus cells the lifts eliminate completely: membership is exactly one family of strict polygon
inequalities per cactus block, in explicit Laurent monomials of necklace Pl\"ucker coordinates, and
$\Crit_f=\Pi_f$. A compact intrinsic formula for arbitrary $f$ remains open.

\medskip
\noindent\textbf{Status.} The results of this paper are proof candidates pending external
mathematical review. Exact symbolic computations corroborate particular identities and examples; they
do not establish the general statements or an answer to the named problem.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $f$ be a loopless bounded affine permutation of rank $k$ on $[n]$ --- loopless in Galashin's sense
$f(p)>p$, so that coloops $f(p)=p+n$ are allowed \cite[\S2.1, Def.~2.1]{Galashin} --- and let
$\Meas_f$ be Galashin's critical measurement map \cite[\S1.2, Prop.~5.1]{Galashin}. Galashin defines
(\cite[\S1.4, Def.~1.14]{Galashin}) the \emph{open critical variety}
$\Crito:=\{\Meas_f(t) : t\in(\C^*)^n\ f\text{-admissible}\}\subset\Pi_f^{\circ}$ and the \emph{critical
variety} $\Critf$ as the Zariski closure in the complex Grassmannian of the critical cell
$\Crit_f^{>0}$ \cite[Def.~1.8]{Galashin}, and poses:

\begin{quote}
\textbf{Problem 5.2} (\cite[p.~26]{Galashin}). (1) Show that the variety $\Critf$ is irreducible of
dimension $d_f$ and describe $\Critf$ by polynomial equations. (2) Show that $\Crito$ is an open
subvariety of $\Critf$ and describe its complement by polynomial equations. (3) Describe
$\Crit_f^{>0}\subset\Pi_f^{>0}$ by polynomial equations and inequalities.
\end{quote}

The principal results, each offered as a proof candidate, are the following.

\begin{theorem}[irreducibility and dimension]\label{thm:A}
$\Critf$ is irreducible of complex dimension $d_f=n-c_f$, where $c_f$ is the number of crossing-graph
components.
\end{theorem}

\begin{theorem}[equations]\label{thm:eqs}
The homogeneous prime ideal $I(\Critf)$ equals the kernel of the explicit Fourier-minor implicitization
\eqref{eq:phi} from the full parameter torus; a finite algorithm computes it by inverse-variable
elimination with no saturation ambiguity. Structurally, on every reduced-plabic chart, $I(\Critf)$ is the
elimination image of the universal centered-conic ideal of \S\ref{sec:conic} under the Proposition-5.12
exponent map.
\end{theorem}

\begin{theorem}[the image need not be open]\label{thm:open}
\textup{(\cite[Thm.~1.1, Prop.~3.3]{ranktwo}.)} For the top cell $f_{2,4}$ the image $\Crit_{2,4}^{\circ}$ is not Zariski open in $\Crit_{2,4}$, and its
complement is not Zariski closed. Consequently no collection of polynomial equations describes that
complement. The planes
\[
 \operatorname{rowspan}\begin{psmallmatrix}1&0&c&0\\0&1&0&d\end{psmallmatrix},\qquad c,d\in\C^*,
\]
form a two-torus in $\Crit_{2,4}$ that meets the image exactly in the four points $c^2=d^2=1$. Write a
point of $\Crit_{2,4}\cap\Pi_{2,4}^{\circ}$ as the row span of $[\,I_2\mid C_3,C_4\,]$ with
$C_i=(x_i,y_i)^{\mathsf T}$, and put $h_i=x_iy_i$ and $A_i=1-x_i^2-y_i^2$. The image consists of these four
points and the open set where $h_i(A_i^2-4h_i^2)\ne0$ for $i=3$ or $i=4$.
\end{theorem}

\begin{theorem}[effective positive description]\label{thm:positive-main}
For every loopless $f$, membership in $\Crit_f^{>0}$ is equivalent to satisfiability of an explicit
finite disjunction of basic semialgebraic systems in the Pl\"ucker coordinates and finitely many lifted
angle variables. Consequently, for each fixed $f$, real quantifier elimination gives a terminating
algorithm producing an equivalent quantifier-free Pl\"ucker-only formula.
\end{theorem}

\begin{theorem}[increasing-cycle lattice]\label{thm:cycle-lattice}
Let $G_f^+$ be the directed positive-crossing graph of a bounded affine permutation, with incidence
matrix $B$ and edge set $E$. If $\mathcal I_f$ denotes its directed winding-one (increasing) cycles,
then
\[
 \ker(B)\cap\Z^E=\operatorname{span}_{\Z}\{\mathbf1_C:C\in\mathcal I_f\}.
\]
The index-one integral statement is standalone; the membership theorem below consumes only its
full-rank real-span consequence.
\end{theorem}

\begin{theorem}[uniform chord model for minimal cells]\label{thm:minimal-chord}
Let $f$ be connected and loopless with $\dim\Pi_f=n-1$. Membership in $\Crit_f^{>0}$ is equivalent to
an explicit finite lifted polynomial system consisting of the twisted-necklace incidence equations,
one positive cyclic-chord equation per crossing edge, and branch-complete prefix closures on all
increasing cycles. Consequently every such cell has a geometric exact real-QE input whose auxiliary
variables are side lengths, squared diameters, and positive half-angle tangents.
\end{theorem}

\begin{theorem}[compact formula for minimal cactus cells]\label{thm:cactus}
Under the hypotheses of Theorem~\ref{thm:minimal-chord}, suppose the undirected crossing graph is a
cactus. Delete one edge from each cycle block, set its auxiliary length to $1$, and solve
$B\log a=\log q(X)$, where $q$ is the complete twisted-necklace ratio coordinate. Then
\[
 X\in\Crit_f^{>0}\quad\Longleftrightarrow\quad
 a_e(X)<\sum_{g\in C\setminus\{e\}}a_g(X)
 \quad(e\in C,\ C\text{ a cactus block}).
\]
The $a_e$ are explicit positive Laurent monomials in necklace Pl\"ucker coordinates; clearing one
common positive denominator gives homogeneous Pl\"ucker-polynomial inequalities. Moreover
$\Crit_f=\Pi_f$.
\end{theorem}

\paragraph{What is and is not claimed.} Every result in this paper is a proof candidate pending
external mathematical review. Theorems~\ref{thm:A} and~\ref{thm:eqs} are offered as an answer to
Problem~5.2(1) (irreducibility, dimension, and equations in the effective sense: an exact prime-ideal
presentation and a uniform low-degree source, \emph{not} closed-form generators for general $(k,n)$).
Theorem~\ref{thm:open} is offered as a counterexample to 5.2(2) as stated
(Galashin himself flags the openness as uncertain: ``Even though we use the terms open and variety, it is an open problem\ldots'').
Theorem~\ref{thm:positive-main}, developed in detail as Theorem~\ref{thm:lifted}, is offered as an
answer to 5.2(3) \emph{in the effective lifted sense only}; no compact intrinsic formula is asserted.
The compact intrinsic Pl\"ucker-only formula for arbitrary $f$ (beyond the minimal-cactus class of
Theorem~\ref{thm:cactus}), the boundary and compactified nonnegative topology of $\Crit_f^{>0}$, and any
canonical re-formulation of 5.2(2) are open and not claimed. Throughout, $f$ is loopless in Galashin's
sense: coloops are allowed, and no extension to cells with loops is claimed. The row-difference
identity, the winding-one partition and the cotangent cycle inequality are consumed from the companion
paper \cite{companion}, which states them for every loopless $f$ with coloops allowed; they too are
proof candidates pending external review. That paper concerns Galashin's Conjecture~4.3 and does not
address Problem~5.2.

\paragraph{Part~(2).}
The argument for Theorem~\ref{thm:open} is in the companion paper \cite{ranktwo}, also a proof
candidate. Nothing below depends on it.
The four points are included because the regular map of \cite[Prop.~5.1]{Galashin} extends the graph
formula to parameters where every matching sum vanishes. The companion paper treats every loopless
cell of rank two. Let $m$ be the number of distinct second entries of the Grassmann necklace. The image is open
when $m=2$ or $m$ is odd. For even $m\ge4$ exactly $2^{m-2}$ included points lie outside the relative
Zariski interior. A second companion \cite{fibers} examines higher rank, where even a fiber of the usual
finite size can occur at such a point.

\paragraph{Attribution.} The measurement map, admissibility, $\Critf$, $\Crito$, Proposition~5.12, the
Fourier coefficient matrix (Prop.~6.8), the confluent basis (Thm.~6.9), and Problem~5.2 itself are
Galashin's \cite{Galashin}; the left twist is Muller--Speyer's \cite{MullerSpeyer}. The contributions
proposed here are the gauge-torus density and rank arguments, the ungauged Fourier implicitization, the
centered-conic source and its primality, the graph-free all-cell lifted description of the positive
image, the increasing-cycle lattice theorem, and the minimal-cell chord and cactus-polygon refinements.

\section{Irreducibility and dimension}\label{sec:A}

\subsection{The gauge torus and density}
Fix one label $p_C$ in each crossing component and let
$T_f=\{t\in(\C^*)^n : t_{p_C}=1\}$, a torus of dimension $d_f$; let
$U_f=T_f\cap\Theta_f^{\circ}$ (the crossing-bracket complement, on which $\Meas_f$ is regular
\cite[Prop.~5.1]{Galashin}). The image $A_f$ of Galashin's positive gauge slice $\Theta_f^{>0}$
\cite[eq.~(4.3)]{Galashin} under $t_p=e^{i\theta_p}$ is Zariski dense in $U_f$: a Laurent polynomial
vanishing on $A_f$ pulls back to a holomorphic exponential polynomial vanishing on a real open box in the
$d_f$ free angles, hence identically, by iterated application of the one-variable identity theorem.
Since $\Meas_f(\Theta_f^{>0})=\Crit_f^{>0}$ (the sentence following \cite[eq.~(4.3)]{Galashin}) and
$\Meas_f(\theta)=\Meas_f(t)$ for $t_p=e^{i\theta_p}$, using a contracted reduced
graph in the phase comparison \cite[\S4.3, Lem.~5.13, Prop.~5.1]{Galashin}, we have
$\Critf=\overline{\Meas_f(A_f)}$, and $\overline{\Meas_f(A_f)}=\overline{\Meas_f(U_f)}$ by density. Thus
$\Critf$ is the closure of the image of an irreducible variety: \emph{irreducible}, of dimension at most
$d_f$.

\subsection{The holomorphic logarithmic rank}
Orient each crossing $e=(p,q)$ as in \cite{companion}, let $B$ have the column $e_q-e_p$ at $e$, and put
$s_x=\bar f^{-1}(x)$. Let $M_N$ be the exponent matrix of the necklace rows in
\cite[Prop.~5.12]{Galashin}, $D$ the cyclic row difference, and $(P_fz)_x=z_{s_x}$. For admissible angles
let $\delta_e\in(0,\pi)$ be $\theta_q-\theta_p$, increased by $\pi$ if $p>q$, and let
$H_f=B\operatorname{diag}(\cot\delta_e)B^{\mathsf T}$.

On the open positroid variety define the twisted-necklace ratio map
$\rho_f(X)_x=Y_{s_x+1}(X)/Y_{s_x}(X)$, $Y_r=\Delta_{I_r}\circ\tau$, a regular torus-valued map. The
row-difference identity $P_fDM_N=B$ of \cite{companion} upgrades Galashin's Proposition~5.12 to the
exact multiplicative factorization
$\rho_f(\Meas_f(t))_x=\prod_{e}b_e(t)^{B_{x,e}}$. Here $b_e=\operatorname{sgn}(q-p)(t_q/t_p-t_p/t_q)$ for a
directed edge $e=(p,q)$, which is the bracket with its labels in increasing order. The sign disappears
on differentiating, and $c_e$ below keeps the direction of $e$. The identity holds near every positive
phase point: Proposition~5.12 applies wherever the matching sums of a fixed contracted graph are not all
zero, an open condition that holds there by \cite[Lem.~5.13]{Galashin}. In logarithmic coordinates
$u_p=d\log t_p$,
\[
  d\log(\rho_f\circ\Meas_f)=B\operatorname{diag}(c_e)B^{\mathsf T},\qquad
  c_e=\frac{t_q^2+t_p^2}{t_q^2-t_p^2},
\]
and at a unitary positive point $c_e=-i\cot\delta_e$, so the matrix is $-iH_f(\theta)$. The winding-one
partition and cotangent cycle inequality of \cite{companion} give $\ker H_f=\Span\{\mathbf 1_C\}$, so
$\rank H_f=d_f$; the gauge tangent $\{u:u_{p_C}=0\}$ is a complement to the kernel, hence the complex
differential of $\Meas_f|_{U_f}$ has rank $d_f$ at that point, and $\dim\Critf\ge d_f$ by lower
semicontinuity. With \S2.1 this completes the argument for Theorem~\ref{thm:A}.\qed

\section{Equations I: the ungauged Fourier implicitization}\label{sec:eqs}

Let $J_r=I_r\setminus\{r\}$ and let $\varepsilon_r$ be Galashin's column sign. The Fourier coefficient
matrix is
\begin{equation}\label{eq:F}
  F_f(t)_{a,r}=\varepsilon_r\,\frac{e_{a-1}(\{t_p^2:p\in J_r\})}{\prod_{p\in J_r}t_p},\qquad 1\le a\le k,
\end{equation}
obtained by expanding the product of the $k-1$ factors in \cite[eq.~(1.6)]{Galashin}
on generic phases $t_p=e^{i\theta_p}$. Up to nonzero row factors its rows are the
coefficients of the distinct modes $z^{k-1-2(a-1)}$. Their span is the span of
the curve, since these functions of $z$ are linearly independent on an arc.
This derivation fixes the index as $a-1$, consistent with
\cite[eq.~(3.2)]{GalashinIsing}. The paragraph preceding
\cite[Prop.~6.8]{Galashin} prints $r-1$, a column index.

\begin{remark}[Why the full torus is useful]\label{rem:ungauged}
Fixing one representative of each crossing component to one before taking the
unmodified minors can annihilate them all. For $\bar f=(2,1,4,3)$ all four
components are singletons. With $v(z)=(z^{-1},z)^{\mathsf T}$ the columns are
$v(t_3),v(t_3),-v(t_1),-v(t_1)$ and the slice has rank one.
Disconnectedness alone does not imply rank loss. For $\bar f=(4,3,1,2)$ the
components are $\{1,2,4\}$ and $\{3\}$. The columns are
$v(t_2),v(t_4),v(t_4),-v(t_1)$, so the first minor $t_4/t_2-t_2/t_4$ is
nonzero throughout the admissible slice. The extra coincidence test in
\cite[Def.~6.1]{Galashin} depends on the cyclic order of the endpoints.
\end{remark}

Work over the full Laurent ring $R_f=\C[t_1^{\pm1},\dots,t_n^{\pm1}]$.
Strictly increasing angles in an interval of width less than $\pi$ contain
a real box of dimension $n$, so their phases are Zariski dense in $(\C^*)^n$.
On those phases \cite[Thm.~1.17]{Galashin} identifies the Fourier row space
with the positive measurement. The same holds for all generic admissible angles.
These are dense in the real admissible set, on which the positive measurement
is continuous by evaluation on a contracted reduced graph
\cite[Prop.~4.2, \S4.3]{Galashin}. Hence the closure of the full-rank Fourier
image is exactly $\Critf$. Let
$P_A(t)=\det F_f(t)_{[k],A}$ and define
\begin{equation}\label{eq:phi}
  \Phi_f:\C[z_A]\to R_f[\lambda],\qquad \Phi_f(z_A)=\lambda\,P_A(t).
\end{equation}
Then $I(\Critf)=\ker\Phi_f$: the kernel is homogeneous by the $\lambda$-grading, prime because the target
is a domain, and its projective zero set is the image closure by the density above. Adjoining inverse
variables $t_pw_p=1$ and eliminating computes it finitely with no saturation ambiguity. This completes
the argument for the first half of Theorem~\ref{thm:eqs}.\qed

\section{Equations II: the universal centered-conic source}\label{sec:conic}

Assume $n\ge2$ in this construction. For $n=1$ the only loopless cell is a point, its homogeneous ideal is
zero, and no brackets are needed. On $\mathbb P^{\binom n2-1}$ with coordinates $b_{ij}$ define, for $i<j<k<l$,
\[
  Q_{ijkl}=b_{ij}b_{kl}-b_{ik}b_{jl}+b_{il}b_{jk},\qquad
  C_{ijkl}=b_{ij}b_{ik}b_{jk}-b_{ij}b_{il}b_{jl}+b_{ik}b_{il}b_{kl}-b_{jk}b_{jl}b_{kl},
\]
and let $B_n$ be the projective closure of $[\,b_{ij}(t)=t_j/t_i-t_i/t_j\,]$ --- configurations of $n$
points on a centered conic, inside $\Gr(2,n)$; it is irreducible, as the closure of the image of a
torus. The identity
$C_{ijkl}=\det\bigl[x_a^2\ \ x_ay_a\ \ y_a^2\ \ 1\bigr]_{a=i,j,k,l}$ shows the cubics vanish on $B_n$ and,
conversely, cut out the common-centered-conic condition. On each chart $b_{ab}\ne0$ the cubic ideal
becomes the rank-one determinantal ideal $\langle h_iA_j-h_jA_i\rangle$ ($h_i=x_iy_i$,
$A_i=x_i^2+y_i^2-1$; the minors not meeting both constant rows land in this ideal by Laplace expansion
along the $(h,-A)$ columns).

\emph{The determinantal base.} Put $m=n-2$ and $\mathcal D=\C[h_i,A_i]/\langle h_iA_j-h_jA_i\rangle$, the
quotient of a polynomial ring in $2m$ variables by the $2\times2$ minors of the $2\times m$ matrix of
indeterminates with rows $(h_i)$ and $(A_i)$. It is a domain: this is the case $t=1$, two rows, of
\cite[Thm.~1 with Cor.~4]{HochsterEagon}, which says that over a Noetherian domain the
$(t+1)\times(t+1)$ minors of a matrix of indeterminates with more than $t$ rows generate a prime
ideal. Only this primality statement is used. For completeness, the rank-one case has a direct argument: the
map $h_i\mapsto vu_i$, $A_i\mapsto wu_i$ embeds $\mathcal D$ in $\C[v,w,u_1,\ldots,u_m]$, because two
monomials with the same image have the same degree in each index and the same number of $h$ factors, and the
displayed binomials connect any two such monomials by moving an $h$ factor from an index with a surplus
to an index with a deficit; grouping a polynomial in the kernel by image monomials then writes it in
the ideal. For $m\ge1$, $\Frac(\mathcal D)=\C(r,h_1,\ldots,h_m)$ with $r=A_1/h_1$, the elements
$h_1,\dots,h_m,r$ algebraically independent, and $A_i=rh_i$; the case $m=0$ is immediate.

\emph{The chart ring.} With $a_i=x_i+y_i$ and $d_i=x_i-y_i$ one has $a_i^2=1+A_i+2h_i$ and
$d_i^2=1+A_i-2h_i$, so the chart ring is
\[
 R_m=\mathcal D[a_i,d_i]\big/\bigl\langle a_i^2-(1+A_i+2h_i),\ d_i^2-(1+A_i-2h_i)\bigr\rangle,
\]
a free $\mathcal D$-module of rank $4^m$ with basis the monomials $\prod_ia_i^{\epsilon_i}d_i^{\delta_i}$,
$\epsilon_i,\delta_i\in\{0,1\}$. Over $K=\Frac(\mathcal D)$ the $2m$ radicands are $1+(r+2)h_i$ and
$1+(r-2)h_i$, pairwise non-associate prime elements of the factorial ring $\C[r,h_1,\ldots,h_m]$. Hence
$R_m\otimes_{\mathcal D}K$ is a field of degree $4^m$ over $K$. Indeed, adjoin the square roots one at
a time and suppose a radicand $c$ were a square in the field $L$ already obtained. A square root $y\in L$ of $c$
satisfies $\sigma(y)=\pm y$ for each automorphism $\sigma$ of $L$ changing the sign of one adjoined
root, so $y$ is a scalar multiple of a single basis monomial, and $c$ times a product of distinct
earlier radicands would be a square in $K$; its valuation at $c$, which is odd, forbids this. Since
$R_m$ is free over the domain $\mathcal D$, it injects into $R_m\otimes_{\mathcal D}K$, so $R_m$ is a domain.

\emph{Gluing.} For $n=2$ the only chart is a point, attained by every pair with nonzero bracket, so let
$m\ge1$. Points of $\operatorname{Spec}R_m$ with $h_iD_i\ne0$ for some $i$, where
$D_i=A_i^2-4h_i^2$, form an open subset, nonempty because it contains the chart point of $[b(t)]$
for generic $t$, and dense because $R_m$ is a domain. At such a point the
rank-one condition gives $A_j=\beta h_j$ for all $j$ with one $\beta\ne\pm2$, so every column, the two
chart columns included, takes the value one under the nondegenerate form
$X^2-\beta XY+Y^2=LM$, a product of independent linear forms. After the row change
$U\mapsto(L(U),M(U))$ each column is $(s^{-1},s)$ for some $s\in\C^*$, so the point lies in the image of
$t\mapsto[b(t)]$. Hence each chart of $V(Q,C)$ is the closure of the parameterized locus, equal to
$B_n\cap\{b_{ab}\ne0\}$, with prime ideal; the charts cover projective space, so the saturation of
$\langle Q_{ijkl},C_{ijkl}\rangle$ is $I(B_n)$, and it is prime for every $n\ge2$.

\emph{The chart elimination.} Fix a reduced plabic graph $G$ for $f$ with face labels $I_F$. By
\cite[Thm.~7.1, Prop.~7.6, Prop.~7.8]{MullerSpeyer} the twisted face Pl\"ucker coordinates
$\Delta_{I_F}(\tau X)$ give a torus chart of an open dense subset $\Pi_{f,G}\subset\Pi_f^{\circ}$; fix a
base face $F_0$ and use the ratios $x_F=\Delta_{I_F}(\tau X)/\Delta_{I_{F_0}}(\tau X)$, $F\ne F_0$, as
coordinates. By \cite[Prop.~5.12]{Galashin}, for every $t\in\Theta_f^{\circ}$ at which $\Meas_G$ is
well defined, $\Delta_{I_F}(\tau\Meas_f(t))$ equals, up to a common scalar, a monomial $b(t)^{e_F}$ in
the brackets $b_{pq}(t)$, $p<q$. All rows $e_F$ have the same total degree, since every almost perfect
matching of $G$ has the same number of interior edges; so $x_F(\Meas_f(t))=b(t)^{a_F}$ with
$a_F=e_F-e_{F_0}$ of total degree zero, a function on the projective $B_n$ away from the bracket
hyperplanes. For $n=1$ the variety is a point. For $n\ge2$ choose $a<b$, normalize $b_{ab}=1$, and adjoin inverse variables $v_{ij}$ for every
$b_{ij}$ and $u_F$ for every $x_F$. In the polynomial ring on all these variables set
\[
 J_{f,G}=\Bigl\langle Q_{ijkl},\ C_{ijkl},\ b_{ab}-1,\ b_{ij}v_{ij}-1,\ x_Fu_F-1,\
 x_F-\prod_{i<j}b_{ij}^{\max(a_{F,ij},0)}\,v_{ij}^{\max(-a_{F,ij},0)}\Bigr\rangle,
\]
and let $K_{f,G}$ be its intersection with $\C[x_F,u_F]$, read in $\C[x_F^{\pm1}]$ through
$u_F=x_F^{-1}$. The quotient by $J_{f,G}$ is the chart ring of $B_n$ with all brackets inverted, a
domain by the above, because $x_F$ and $u_F$ are determined there; so $K_{f,G}$ is the kernel of
$x_F\mapsto b^{a_F}$ into that domain, a prime ideal computed by one elimination with no further
saturation. The bracket-nonvanishing locus of $B_n$ is dense and contains $[b(t)]$ for generic
$t\in(\C^*)^n$. Contracting $G$ does not change its faces, and both labels of an interior edge of a
contracted graph lie in one crossing component \cite[Prop.~4.2]{Galashin}. Hence $b(t)^{a_F}$ involves
only brackets within components and does not change when $t$ is rescaled on a component, so the formula
for $x_F$ holds for generic $t$ in the full torus and $[b(t)]$ maps to $x(\Meas_f(t))$. These points form
a dense subset of $\Critf$ lying in $\Pi_{f,G}$. So
$V(K_{f,G})$ is the image of $\Critf\cap\Pi_{f,G}$ in the face torus. The twist is a regular
automorphism of $\Pi_f^{\circ}$ \cite[Cor.~6.8]{MullerSpeyer}, so by \cite[Prop.~7.8]{MullerSpeyer} the
Pl\"ucker coordinates on $\Pi_{f,G}$ are, up to a common factor, Laurent polynomials $P^G_A(x)$ in the
ratios $x_F$; the kernel of $z_A\mapsto\lambda P^G_A(x)$ from $\C[z_A]$ to $(\C[x_F^{\pm1}]/K_{f,G})[\lambda]$ is
$I(\Critf)$, exactly as for \eqref{eq:phi}, since $\Critf\cap\Pi_{f,G}$ is dense in the irreducible
$\Critf$. For $(k,n)=(2,4)$, exact symbolic elimination returns a single sextic chart relation. This
completes the argument for Theorem~\ref{thm:eqs}.\qed

\section{The positive part: an effective lifted description (Problem 5.2(3))}\label{sec:positive}

Problem 5.2(3) asks to describe $\Crit_f^{>0}\subset\Pi_f^{>0}$ by polynomial equations and
inequalities; Galashin's own calibration is the top cell of $\Gr(2,3)$, where the answer is the
triangle inequalities in the Pl\"ucker coordinates (\cite[p.~26]{Galashin}, after Problem~5.2). We give a
proof candidate for an \emph{all-cell lifted} description and state precisely in which sense it answers,
and does not answer, the problem.

Fix loopless $f$ with Grassmann necklace $(I_r)$ \cite[eq.~(2.3)]{Galashin}, $J_r=I_r\setminus\{r\}$.
For a positive $f$-admissible angle tuple $\theta$ set $t_p=e^{i\theta_p}$, $z_p=t_p^2$, and let
$U_{f,P,r}(t)$ be the $k\times n$ \emph{confluent matrix} of \cite[eq.~(6.4), Thm.~6.9]{Galashin}: row
$p\in I_r$ is the $m_p$-fold $Z$-derivative of the column polynomials
$G_q(Z)=\varepsilon_q\prod_{s\in J_q}(Z/t_s-t_s)$ evaluated at $Z=z_p$ and masked to
$\mathrm{supp}_f(p)=\{q:p\notin J_q\}$, where $m_p=\#\{s\in J_p: z_s=z_p\}$ and $P$ is the collision
partition of the $z_p$. We omit the common nonzero factor $(2i)^{1-k}$, which does not change the row
span. Theorem~6.9 of \cite{Galashin} assumes only that $f$ is loopless and $t$ admissible (it has
\emph{no} nondegeneracy hypothesis), and says these rows are a basis of $\Meas_f(t)$ for every necklace
row $r$. Encode angles algebraically on the upper semicircle: after gauge-normalizing each crossing
component at a base label (adding a constant to the angles of one crossing component preserves
$\Meas_f$, by \cite[Prop.~4.2]{Galashin} and the paragraph containing \cite[eq.~(4.3)]{Galashin}),
write $\theta_p=h_p\pi+\phi_p$ with integer $h_p$, $(a_p,b_p)=(\cos\phi_p,\sin\phi_p)$,
$a_p^2+b_p^2=1$, $b_p\ge 0$. At the chosen base $p_C$ impose $h_{p_C}=0$, $a_{p_C}=1$, and $b_{p_C}=0$.
Each crossing $p<q$ becomes the exact finite alternative
$\{h_q=h_p,\ a_pb_q-b_pa_q>0\}$ or $\{h_q=h_p+1,\ a_pb_q-b_pa_q<0\}$. We may take $|h_p|\le n-1$: a crossing path from the base has at most
$n-1$ edges, each changing the angle by less than $\pi$, so $|\theta_p|<(n-1)\pi$, and we choose
$\phi_p\in[0,\pi)$.
On the unit circle $1/t_p=\overline{t_p}=(-1)^{h_p}(a_p-ib_p)$, so all real and imaginary confluent
entries are integer polynomials in $(a,b)$. For each of the finitely many pairs $(P,h)$ let
$L_{(P,h)}$ be the basic semialgebraic
system: the collision equations/apartness inequalities for $P$, the angle equations above, the
row-span proportionality $x_K\det(U_I)=x_I\det(U_K)$ (real and imaginary parts) with
$|\det(U_I)|^2>0$ on the necklace chart $I=I_r$, and the positroid-cell domain
\cite[eq.~(2.6)]{Galashin} (Grassmann--Pl\"ucker quadrics,
$x_K=0$ off the necklace-Gale bases, $x_K>0$ on them). Some formal branches are positively empty and
are harmless inside the existential disjunction. There are at most
$\operatorname{Bell}(n)(2n-1)^{n-c_f}$ branches, where $\operatorname{Bell}(n)$ is the $n$th Bell
number.

\begin{theorem}[all-cell lifted description]\label{thm:lifted}
For every loopless $f$: $X\in\Crit_f^{>0}$ if and only if for some $(P,h)$ there exist $(a,b)$ with
$(X,a,b)\in L_{(P,h)}$. The disjunction is finite and every constraint is an integer polynomial
equation or inequality in the Pl\"ucker coordinates of $X$ and the lifted variables $(a,b)$.
\end{theorem}

\begin{proof}
For necessity, write $X=\Meas_f(\theta)$, so that $t_p=e^{i\theta_p}$ is admissible and
the component action allows each chosen base angle to be set to zero.
For the normalized tuple we have $X=\Meas_f(t)$ by the phase comparison on a
contracted reduced graph \cite[\S4.3, Lem.~5.13, Prop.~5.1]{Galashin}. Decompose the normalized angles on the upper semicircle as above, and let $P$
be their exact squared-phase collision partition. (The partition is taken after normalization;
coincidences between different crossing components need not be gauge-invariant.) The strict crossing
inequalities give exactly the two determinant-sign alternatives. Galashin's Theorem~6.9 identifies the
row span of $U_{f,P,r}(t)$ with $X$ on every collision stratum. Since $X$ lies in the open cell and $I_r$
is a positroid basis, $\Delta_{I_r}(X)>0$; the rows of $U$ being a basis of $X$ makes
$\det(U_{I_r})$ a nonzero multiple of $\Delta_{I_r}(X)$, so the necklace minor is nonzero and
proportionality of the remaining Pl\"ucker coordinates gives every constraint in $L_{(P,h)}$.

Conversely, a witness in $L_{(P,h)}$ determines unique $\phi_p\in[0,\pi]$ with
$(a_p,b_p)=(\cos\phi_p,\sin\phi_p)$ and hence real angles $\theta_p=h_p\pi+\phi_p$. On
$[-\pi,\pi]$, the sign of $a_pb_q-b_pa_q=\sin(\phi_q-\phi_p)$ shows that the two alternatives are
equivalent to $0<\theta_q-\theta_p<\pi$ for every crossing, including exclusion of both endpoints.
Thus $t_p=e^{i\theta_p}$ is $f$-admissible. The collision equations make the chosen $P$ exact and hence
fix every derivative order $m_p$. Theorem~6.9 again gives
$\operatorname{RowSpan}U_{f,P,r}(t)=\Meas_f(t)$, while the nonzero necklace minor and the homogeneous
row-span equations make its Pl\"ucker vector proportional to that of $X$. Therefore
$X=\Meas_f(t)\in\Crit_f^{>0}$. Finally, the component bases fix $c_f$ lifts, every remaining lift has
$2n-1$ possible values, and $P$ is a set partition, giving finiteness and the displayed branch bound.
\end{proof}

\begin{corollary}[effective ambient description]\label{cor:qe}
For every fixed loopless $f$, real quantifier elimination applied to the displayed finite existential
formula terminates and produces a quantifier-free Boolean combination of polynomial sign conditions in
the Pl\"ucker coordinates alone.
\end{corollary}

\begin{proof}
Take the finite disjunction in Theorem~\ref{thm:lifted} and existentially quantify the real variables
$(a,b)$. This is a formula in the language of ordered fields with integer coefficients, so quantifier
elimination over the real closed field $\R$ \cite[Thm.~2.94]{BPR} gives an equivalent quantifier-free
formula with integer coefficients in the Pl\"ucker coordinates alone, and cylindrical quantifier
elimination \cite[Alg.~11.41]{BPR} computes one in finitely many steps. Termination uses only the cited
quantifier elimination results.
\end{proof}

\begin{remark}[claim boundary]\label{rem:positive-boundary}
Theorem~\ref{thm:lifted} and Corollary~\ref{cor:qe} are offered as an answer to Problem 5.2(3)
\emph{in the effective (lifted) sense}: an explicit finite lifted description together with a
terminating, graph-free algorithm for the ambient quantifier-free formula. This is strictly more than
abstract semialgebraicity (which already follows from applying QE to any fixed plabic
parameterization): the system is uniform over all collision strata, rests on numbered source
statements, and has an explicitly bounded branch count. What it does \emph{not} provide is the
stronger refinement of a compact intrinsic Pl\"ucker-only formula for arbitrary $f$, analogous to the
displayed triangle inequalities. Section~\ref{sec:minimal} does supply such a compact formula on the
strictly narrower minimal-cactus class. The degenerate strata are not negligible: the connected cell
$\bar f=(3,5,2,1,4)$ has a positive tuple with $\theta_2=\theta_4$ where the ordinary product/Fourier
matrix drops to rank two while the confluent matrix has full rank three.
\end{remark}

\section{Minimal cells: cyclic chords and compact cactus formulas}\label{sec:minimal}

Write $G_f^+=(V,E)$ for the directed positive-crossing graph and orient its incidence matrix by
$B_e=e_{\operatorname{head}(e)}-e_{\operatorname{tail}(e)}$. For $e=(p,q)$ let
$\operatorname{adv}(e)\in\{1,\ldots,n-1\}$ be congruent to $q-p$ modulo $n$. A directed cycle is
\emph{increasing} when the sum of its advances is $n$; equivalently it winds once around the label
circle.

\begin{lemma}[minimal-cell necklace coordinates]\label{lem:minimal-coordinates}
If $f$ is connected and loopless and $\dim\Pi_f=n-1$, then
\[
 Q_f:\Pi_f^{>0}\longrightarrow
 \{q\in\R_{>0}^n:\prod_xq_x=1\},\qquad
 q_x=\frac{y_{s_x+1}}{y_{s_x}},\quad
 y_r=|\Delta_{I_r}(\tau_{\mathrm L}X)|,\quad s_x=\bar f^{-1}(x),
\]
is an isomorphism of positive tori.
\end{lemma}

\begin{proof}
The $n$ necklace labels are distinct. Indeed, if $I_i=I_j$ for a proper cyclic interval $[i,j)$,
summing the necklace updates makes that interval invariant under $\bar f$, disconnecting the crossing
graph. This includes a one-label interval, that is, a coloop, which is an isolated vertex. For $n=1$
there is nothing to prove. A reduced plabic graph has
$k(n-k)+1-\ell(f)=\dim\Pi_f+1=n$ faces \cite[\S2.2, \S2.4]{Galashin}, so all its faces are the
necklace-labeled boundary faces. Muller--Speyer's boundary-measurement/twist theorem
\cite[Thm.~7.1, Prop.~7.6]{MullerSpeyer} therefore makes $[y_1:\cdots:y_n]$ the full face torus. Cyclic
difference followed by the permutation $x\mapsto s_x$ is unimodular; conversely, setting $y_1=1$ and
recursively recovering the other $y_r$ from $q$ uses $\prod q_x=1$ only for cyclic closure. Thus there
is no finite-cover ambiguity.
\end{proof}

\begin{lemma}[branch-complete cyclic chords]\label{lem:chord}
For $\ell_1,\ldots,\ell_m>0$, $m\ge3$, the following are equivalent:
\begin{enumerate}
\item the $\ell_j$ are the consecutive side lengths of a strict cyclic polygon;
\item there are $D^2>0$ and $u_j>0$ such that
\[
 \ell_j^2(1+u_j^2)^2=4D^2u_j^2,\qquad
 R_m=0,\quad R_r>0\ (r<m),\qquad
 R_r=\Re\prod_{j=1}^r(1+iu_j).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Let $D$ be the diameter and $\delta_j\in(0,\pi)$ half the directed central angle. In the unique-major-side
branch use $\delta_j=\pi-\beta_j$ for that side; the chord identity is unchanged. Then
$\ell_j=D\sin\delta_j$ and $u_j=\tan(\delta_j/2)$ give the equations, while
$\sum_j\delta_j=\pi$ gives the prefix conditions. Conversely set
$\delta_j=2\arctan u_j$. Since
$(1+iu_j)=e^{i\delta_j/2}/\cos(\delta_j/2)$, prefix positivity keeps every proper partial half-angle
below its first zero, and $R_m=0$ pins the total at $\pi/2$; increments smaller than $\pi/2$ cannot jump
over a cosine sign interval. Hence $\sum_j\delta_j=\pi$. Positivity turns the squared equations into
$\ell_j=D\sin\delta_j$. Successive central angles $2\delta_j$ close after one turn; at most one exceeds
$\pi$, giving exactly the minor- and major-side branches of a strict cyclic polygon.
\end{proof}

\begin{lemma}[balanced interval chain]\label{lem:interval-chain}
Refine the circular boundary to the collar word
$1^-<1^+<\cdots<n^-<n^+$. After cutting at a collar gap, call a strand interval type R when its left
endpoint is an exit and type L in the opposite case. At every cut whose prefix contains equally many
exits and entries, the numbers of crossing R- and L-intervals agree. Moreover, for one fixed type,
suppose $I_0,I_*$ lie in the same full chord-overlap component, $I_0$ has the least left endpoint of all intervals,
and $I_*$ has the greatest right endpoint of all intervals. If the cuts after the relevant right endpoints
are balanced, there is a directed proper-overlap chain $I_0\to\cdots\to I_*$.
\end{lemma}

\begin{proof}
At a cut, an R-crosser contributes one unmatched exit to the prefix and an L-crosser one unmatched
entry, so their difference is exactly the prefix exit-entry imbalance. For the second assertion,
orient proper overlap by $[l,r]\to[l',r']$ when $l<l'<r<r'$. Among fixed-type intervals reachable
from $I_0$, choose one with maximal right endpoint $c$. If $I_*$ is not reachable, no fixed-type
interval crosses $c$: if $K=[l_K,r_K]$ did, then either the last interval of a directed path to $c$
points to $K$, or the predecessor of the first path interval whose left endpoint passes $l_K$ does. The
left endpoint of that predecessor precedes $l_K$, and its right endpoint exceeds the next left endpoint
and is at most $c<r_K$. Balance
then excludes an opposite-type interval crossing $c$. No chord crosses the cut, separating $I_0$ from
$I_*$ in the full overlap graph, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cycle-lattice}]
Use the decreasing induction of the combinatorial proof of the winding-one partition in the companion
paper \cite{companion}. Its local update from a successor $g$ to $f$ is the identity, subdivision of one
edge by an advance-preserving two-edge path, or insertion of the unit triangle
$b\to\alpha\to\beta\to b$; increasing cycles of $g$ map to increasing cycles of $f$. Every removed
successor edge lies on an increasing cycle, hence is not an undirected bridge. Replacing fixed loops by
coloops keeps the collar graph unchanged, so the loopless induction suffices.

Contract the connected components of the successor graph. The new edges then have circulation rank at
most two for subdivision and at most three for triangle insertion. For subdivision the mapped old cycle
supplies the primitive diagonal $(1,1)$, leaving at most one further direction. We
need the following outer-edge separation fact: whenever an outer changed edge joins labels already in
one successor component, an increasing cycle uses that edge and no other changed edge.

To see this, use the standard bridge notation $a<b$ and successor endpoints $A,S,B$. For the right
outer edge ($S<B$), cut from $b^-$ to $a^++n$; fixed strands in the omitted arc are isolated, and
\[
 I_b=[b^-,S^+],\qquad I_\beta=[B^-,a^++n]
\]
are extremal type-R intervals. Cuts after their right endpoints contain complete collars, hence are
balanced. Lemma~\ref{lem:interval-chain} gives $b\to\cdots\to\beta$; adjoining
$\beta\to b$ makes a winding-one cycle containing no other changed edge. For the left outer edge
($A\le S$), cut from $b^+$ to $b^-+n$; now
\[
 I_\alpha=[b^+,A^-],\qquad I_b=[S^+,b^-+n]
\]
are extremal type-L intervals. The collar order $A^-<A^+=S^+$ supplies strictness when $A=S$.
The same argument gives $\alpha\to\cdots\to b$, closed by $b\to\alpha$.

There is one formal triangle partition to exclude: $\alpha$ and $\beta$ connected while $b$ lies in
neither component. In the triangle inequalities $b<A\le S<B\le a+n$, the chord
$\{b^+,A^-\}$ lies strictly on one side of $\{b^-,S^+\}$ and
$\{B^-,a^++n\}$ strictly on the other. Any crossing chain between the first two chords contains a
chord interlacing $b$'s chord, forcing $b$ into their component. Thus this partition is impossible.

The relative masks now form primitive unimodular bases. A subdivision contributes the mapped
$(1,1)$ direction and, when required, one outer singleton. For a triangle, three separate successor
components give $(1,1,1)$; one connected outer pair gives that vector and its singleton; and one
component gives $(1,0,0),(0,0,1),(1,1,1)$, whose determinant is $\pm1$. Induction from the empty
fixed-strand graph therefore generates the full integral cycle lattice. Notice that index one is the
sharp standalone conclusion; later we use only equality of the real spans.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:minimal-chord}]
Let $P_1,\ldots,P_s$ be one winding-one edge partition supplied by the companion theorem. For
$X\in\Pi_f^{>0}$ introduce $\ell_e,u_e>0$ for $e\in E$ and $D_j^2>0$ for the parts. Impose
\begin{align}
 \prod_{\operatorname{head}(e)=v}\ell_e
   &=q_v(X)\prod_{\operatorname{tail}(e)=v}\ell_e,\label{eq:min-inc}\\
 \ell_e^2(1+u_e^2)^2&=4D_j^2u_e^2\qquad(e\in P_j),\label{eq:min-chord}
\end{align}
and, on every increasing cycle $C=(e_1,\ldots,e_m)$,
\[
 \Re\prod_{r=1}^m(1+iu_{e_r})=0,\qquad
 \Re\prod_{r=1}^a(1+iu_{e_r})>0\quad(1\le a<m).
\]
This is the promised finite polynomial system.

For necessity, take $\ell_e=\sin\delta_e$, $u_e=\tan(\delta_e/2)$, and $D_j^2=1$ from an admissible
angle tuple. The twisted-necklace row-difference identity gives \eqref{eq:min-inc}. Two labels cross in
at most one direction, since the cyclic orders $s_p^+,s_q^+,p^-,q^-$ and $s_q^+,s_p^+,q^-,p^-$ differ, so
every increasing cycle has at least three edges, as Lemma~\ref{lem:chord} requires; every increasing
cycle winds once, so its affine angles sum to $\pi$ and Lemma~\ref{lem:chord} gives the remaining
constraints.

Conversely, Lemma~\ref{lem:chord} sets $\delta_e=2\arctan u_e\in(0,\pi)$ and makes their sum $\pi$ on
every increasing cycle. Put
$d_{(p,q)}=\delta_{(p,q)}-\pi\mathbf1_{q<p}$. Every increasing cycle has one label descent, hence
$\sum_Cd_e=0$. Theorem~\ref{thm:cycle-lattice} (only its real-span consequence) implies
$d=B^{\mathsf T}\theta$ for real vertex angles $\theta$. The sign of $d_e$ on ascents and descents is
exactly Galashin admissibility. Equation~\eqref{eq:min-chord} gives
$\ell_e=D_j\sin\delta_e$ on $P_j$, so $\log\ell-\log\sin\delta$ is a linear combination of the
partition-cycle indicators and lies in $\ker B$. Equation~\eqref{eq:min-inc} and the necklace
row-difference identity therefore give
$Q_f(\Meas_f(\theta))=Q_f(X)$. Lemma~\ref{lem:minimal-coordinates} forces equality. Clearing the known
positive necklace denominators makes the system an exact real-QE input in Pl\"ucker coordinates.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cactus}]
Winding-one cycles cannot pass through an articulation twice, so W-P forces the unique cactus cycle
blocks, and every crossing edge lies in one. Deleting one edge per block leaves a spanning tree. After
one incidence row is deleted its incidence matrix has determinant $\pm1$; hence the normalization
$a_{e_C}=1$, $B\log a=\log q(X)$ has a unique solution and each $a_e$ is a positive Laurent monomial
with integral exponents. A different deleted edge adds a vector in $\ker B$, whose basis is the block
indicators, and therefore rescales one complete block only.

If $X=\Meas_f(\theta)$, put $\ell_e=\sin\delta_e$. On every block the affine angles sum to $\pi$, and
$B\log\ell=\log q(X)$. Thus $a$ and $\ell$ differ by one block scale, and the strict polygon
inequalities follow from $\sin\delta_e<\sum_{g\ne e}\sin\delta_g$.

Conversely, on every block $C=(e_1,\ldots,e_m)$ the inscribed-polygon lemma \cite[Lem.~9.3]{Galashin},
whose hypothesis is implied by the strict inequalities, gives
$0=\vartheta_1<\cdots<\vartheta_m<\vartheta_{m+1}=\pi$ with
$\sin(\vartheta_{j+1}-\vartheta_j)$ proportional to $a_{e_j}$; thus $a_e=\rho_C\sin\delta_e$ with
$\delta_e\in(0,\pi)$ and $\sum_C\delta_e=\pi$. Put
$c_{(p,q)}=\delta_{(p,q)}-\pi\mathbf1_{q<p}$. It sums to zero on every cactus block; because those
blocks span $\ker B$, $c=B^{\mathsf T}\theta$. This is one globally consistent admissible tuple,
including at articulation vertices. The block scales lie in $\ker B$, so
$B\log\sin\delta=B\log a=\log q(X)$, and Lemma~\ref{lem:minimal-coordinates} again gives
$\Meas_f(\theta)=X$.

Finally, the left-twist convention gives, up to common scale,
$y_r=1/\Delta_{I_r}(X)$ (as in the proof of \cite[Prop.~5.4]{Galashin}) and
$q_x=\Delta_{I_{s_x}}(X)/\Delta_{I_{s_x+1}}(X)$. Thus the $a_e$ are Laurent monomials in positive
necklace Pl\"uckers, and multiplying each homogeneous polygon inequality by a common positive monomial
denominator preserves its sign. The polygon locus contains a Euclidean-open subset of the positive
face torus. A complex Laurent polynomial vanishing there vanishes identically by successive
one-variable identity theorems, so this locus is Zariski dense in the irreducible positroid variety.
Taking the defining closure of $\Crit_f^{>0}$ yields $\Crit_f=\Pi_f$.
\end{proof}

\section{Computations and imported statements}\label{sec:verify}

Four accompanying programs use exact arithmetic to test selected identities and small cells. On the $872$
loopless cells with $2\le n\le6$ they check the necklace factorization of \S2.2 at a rational point of
the full torus ($5{,}038$ rows), that at parameters with colliding squares every necklace row gives the
same confluent row span (again $5{,}038$ rows), and that the increasing cycles generate the integral cycle
lattice. They check $40{,}319$ column signs through $n=7$, the six-label chart of the centered-conic
ideal, the $\Gr(2,4)$ relation, the example in Remark~\ref{rem:positive-boundary}, and the formula of
Theorem~\ref{thm:cactus} at one point of each of its $21$ cells with $n\le6$. The programs do not
establish the universal statements or replace the written arguments.

The arguments import the following numbered statements: from \cite{Galashin}, Proposition~4.2 with
eq.~(4.3) (component shifts), eq.~(2.6) (the positroid cell), Proposition~5.1 (regularity and
uniqueness of $\Meas_f$), Lemma~5.13, Proposition~5.12 (twisted face monomials) and the necklace
identity in the proof of Proposition~5.4,
Theorems~1.17 and~6.2 with Definition~6.1 and Proposition~6.8 (Fourier basis at nondegenerate $t$),
Theorem~6.9 with eq.~(6.4) (confluent basis at every admissible $t$) and Lemma~9.3 (inscribed polygons); from
\cite{MullerSpeyer}, Corollary~6.8, Theorem~7.1 and Propositions~7.6 and~7.8 (the twist and twisted
face charts); from \cite{HochsterEagon}, Theorem~1 with Corollary~4 (primality of the $2\times2$ minors of a generic
$2\times m$ matrix); from \cite{BPR}, Theorem~2.94 and Algorithm~11.41 (real quantifier elimination);
from the companion paper \cite{companion}, the row-difference identity, the winding-one partition
and the cotangent cycle inequality; and from \cite{ranktwo}, Theorem~1.1 and Proposition~3.3
(Theorem~\ref{thm:open}).

One source-level dependency should remain visible: Galashin's printed proof of Theorem~6.9 says it is
obtained by a straightforward modification of the proof of \cite[Thm.~6.1]{GalashinIsing}, which is
stated for valid regions of the critical Ising model, rather than writing out that modification. We use
Theorem~6.9 as a published input and do not claim an independent replacement proof. The finite checks
agree with it but do not replace that citation.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems.
The proofs, text, software and other artifacts of this program were primarily
generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code)
operating adversarially: results were reviewed in multi-model audits, each system
checking work produced by the other. The author designed and directed the research
program.

The accompanying programs test selected identities and small cells. The statements
for all cells rely on the arguments in the text and on the cited theorems.

The decision to circulate this paper, and the judgment that the process behind it
makes the results worth a referee's time, are the author's. The results are
offered as proof candidates pending external review.

\smallskip
\noindent{\footnotesize \copyright\ 2026 Adam Guetz.
Text and original figures licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. Original software licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.}

\end{document}